\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[skip=0.75\baselineskip,indent=0pt]{parskip}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{0,56,164}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={The Minimum Maximum Degree Of Triangle-Free Graphs Of Diameter Two},pdfauthor={Samuel Korsky}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\F}{\mathbb F}
\newcommand{\arxivref}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{The Minimum Maximum Degree Of Triangle-Free Graphs Of Diameter Two}
\author{Samuel Korsky}
\date{September 15, 2026}
\hypersetup{pdfsubject={A preprint on the sharp asymptotic in Alon's diameter-two problem},pdfkeywords={triangle-free graph, diameter two, maximum degree, saturation, polarity graph}}
\begin{document}
{\setlength{\parskip}{0pt}\maketitle}

\smallskip

\begin{abstract} \noindent Let $f(n)$ be the smallest possible maximum degree of a triangle-free graph on $n$ vertices with diameter two. We prove that $f(n)=(1+o(1))\sqrt n$, answering a question of Alon and determining the sharp asymptotic in a problem of Erd\H{o}s and Pach. \end{abstract}

\section{Introduction}

How small can the maximum degree of a triangle-free graph of diameter two be? For $n\ge3$, write $f(n)$ for the minimum of $\Delta(G)$ over all triangle-free graphs $G$ on $n$ vertices with $\operatorname{diam}(G)=2$. A graph of maximum degree $d$ and diameter two has at most $1+d+d(d-1)=d^2+1$ vertices. Consequently, \begin{equation}\label{eq:lower} f(n)\ge\sqrt{n-1}. \end{equation} We show that this lower bound is asymptotically sharp.

\begin{theorem}\label{thm:main} As $n\to\infty$, $f(n)=(1+o(1))\sqrt n$. \end{theorem}

The problem belongs to a line of questions of Erd\H{o}s and Pach on independent sets and large stars in graphs of diameter two. Their 1985 paper \cite{erdospach} already considers the relevant extremal quantity and reports an upper bound $f(n)=O(\sqrt n\log n)$ due to Erd\H{o}s and Fajtlowicz. Erd\H{o}s returned to the problem in \cite[p.~229]{erdos}, and it is recorded as Problem~133 in Bloom's collection \cite{bloom}. The conjecture of Erd\H{o}s and Pach was that $f(n)/\sqrt n\to\infty$. Erd\H{o}s also reported Simonovits's observation that Kneser graphs give a sublinear upper bound. The graph on the $m$-subsets of a $(3m-1)$-element set, with disjoint sets adjacent, is triangle-free and has diameter two for $m\ge2$. Its degree gives $f(n)\le n^{1-c}$ for some absolute constant $c>0$ along the corresponding sequence of orders.

The literature developed under several equivalent formulations. Hanson and Seyffarth \cite{hanson} had already established $f(n)=O(\sqrt n)$ in 1984. Further constructions through sum-free sets appear in Clark and Pedersen \cite{clark} and Haviv and Levy \cite{haviv}. In particular, Haviv and Levy obtain regular triangle-free graphs of diameter two and degree $O(\sqrt n)$ for every sufficiently large order $n$. In this setting, a symmetric sum-free subset of an abelian group defines a triangle-free Cayley graph, and a suitable completeness condition gives diameter two. There is a limit to the improvement possible with abelian Cayley graphs. If the connection set has size $d$, every group element reached in two steps is a sum of an unordered pair of connection elements. The order is therefore at most $1+d+\binom{d+1}{2}$, which forces $d\ge(\sqrt2-o(1))\sqrt n$.

For every sufficiently large $n$, F\"uredi and Seress \cite[Theorem~6.1]{furedi} obtained the stronger bound \begin{equation}\label{eq:previous} f(n)\le\left(\frac{2}{\sqrt3}+o(1)\right)\sqrt n. \end{equation} Alon \cite[Section~3]{alon} revisited the problem, summarized these results, and conjectured the sharp asymptotic in Theorem~\ref{thm:main}. His paper also treats the related problem of Erd\H{o}s and Gy\'arf\'as of completing a given sparse triangle-free graph to diameter two. The present problem asks for an extremal graph of each order, without prescribing an initial graph.

There is also an equivalent saturation formulation. A graph is $K_3$-saturated if it is triangle-free and adding any missing edge creates a triangle. For $n\ge3$, this is equivalent to being triangle-free with diameter two, since every nonadjacent pair must have a common neighbor. Thus Theorem~\ref{thm:main} determines the minimum possible maximum degree of a $K_3$-saturated graph asymptotically. This connects the problem to the study of saturated graphs with restrictions on their degrees, including the work of Hanson and Seyffarth \cite{hanson}, F\"uredi and Seress \cite{furedi}, and Alon, Erd\H{o}s, Holzman and Krivelevich \cite{aehk}.

The lower bound \eqref{eq:lower} is the diameter-two Moore bound. Exact equality is highly restrictive. By the Hoffman--Singleton theorem, the only possible degrees of regular Moore graphs of diameter two are $2$, $3$, $7$, and $57$, with existence in degree $57$ unresolved \cite{hoffman}. Our result concerns asymptotic equality and imposes no regularity condition. For context, Cames van Batenburg and the author \cite{cames} recently proved that the Moore bound can be approached asymptotically for every fixed diameter without a triangle-free restriction. The proof below is independent of that construction.

We replace each vertex of an orthogonal polarity graph by an affine plane. Inside each plane, edges run between columns that are adjacent in an auxiliary graph. Two nonadjacent columns then have a whole column in which to find a common neighbor.

All graphs in the proof are finite and simple. We write $N_G(v)$ for the neighborhood of $v$, $d_G(v)$ for its degree, and $\delta(G)$ and $\Delta(G)$ for the minimum and maximum degrees of $G$. We use the prime number theorem only through the fact that consecutive primes have ratio tending to one.

\section{A Local Construction}

In the affine plane $\F_q^2$, write $C_a=\{(a,b):b\in\F_q\}$ for the vertical column with first coordinate $a$. The nonvertical lines of slope $s$ are the level sets of $(a,b)\mapsto b-sa$.

\begin{lemma}\label{lem:slopes} For every sufficiently large prime $q$ and every integer $1\le r\le q/3$, there are a triangle-free graph $J$ of diameter two on the $q$ columns, with $\Delta(J)=O(\sqrt q)$, and a set $T\subseteq\F_q$ of $r$ slopes with the following property. For every point $x$ and every nonvertical line $L$ missing $x$, there is a point $y\in L$ whose column is adjacent in $J$ to the column of $x$ and for which $xy$ has slope outside $T$. \end{lemma}

\begin{proof} By \eqref{eq:previous}, choose a triangle-free graph $J$ of diameter two on the columns with $\Delta(J)=O(\sqrt q)$. Counting vertices within distance two of $C_a$ gives $q-1\le d_J(C_a)\Delta(J)$, so $\delta(J)\ge c\sqrt q$ for some absolute constant $c>0$.

Choose $T$ uniformly among the $r$-subsets of $\F_q$. Fix $x\in C_a$ and a nonvertical line $L$ missing $x$. Each column in $N_J(C_a)$ meets $L$ in one point. The lines from $x$ to these points are nonvertical and have distinct slopes, since a line through $x$ meets $L$ at most once. The probability that $T$ contains all these slopes is at most $(r/q)^{d_J(C_a)}\le 3^{-\delta(J)}$. Summing over fewer than $q^4$ pairs $(x,L)$ gives a probability of failure at most $q^4\,3^{-c\sqrt q}=o(1)$. \end{proof}

\section{The Global Construction}

Let $p$ be a sufficiently large prime. The vertices of the Erd\H{o}s--R\'enyi orthogonal polarity graph $B_p$ are the one-dimensional subspaces of $\F_p^3$. Distinct vertices $[u],[v]$ are adjacent when $u\cdot v=0$, where $\cdot$ is the standard dot product. There are $p^2+p+1$ vertices, and each orthogonal complement is a projective line with $p+1$ points. Omitting the vertex itself when necessary gives $\Delta(B_p)\le p+1$.

The orthogonal complements of two distinct vertices meet in exactly one projective point. Thus two distinct vertices have at most one common neighbor, and each edge belongs to at most one triangle. For nonadjacent vertices the intersection is distinct from both endpoints and supplies a common neighbor.

Let $q$ be the least prime at least $3(p+1)$, and take $J$ and $T$ from Lemma~\ref{lem:slopes} with $r=p+1$. Replace each base vertex $v$ by a copy $W_v$ of $\F_q^2$. At $v$, pair the two incident edges belonging to each base (pre-replacement) triangle, leaving all other edges unpaired. These pairs are disjoint. Assign one slope from $T$ to each pair or single edge, with distinct slopes for different pairs and single edges. Write $D_v$ for the set of slopes used at $v$. If $vw$ receives slope $s$ at $v$, write $\ell_{vw}(a,b)=b-sa$.

Inside $W_v$, join two points if their columns are adjacent in $J$ and the line between them has slope outside $D_v$. Totally order the base vertices. For each base edge $u<v$, join $(u,x)\in W_u$ and $(v,y)\in W_v$ when \begin{equation}\label{eq:cross-edges} \ell_{uv}(x)-\ell_{vu}(y)=1. \end{equation} The neighbors of a point in each adjacent copy form a nonvertical line of $q$ points. Write $G_p$ for the resulting graph.

We first check that $G_p$ is triangle-free. A triangle within one copy would project to a triangle in $J$. In a triangle meeting two copies, the endpoints of the internal edge would have equal values under the form assigned to the other copy. Their joining line would therefore have a forbidden slope. Finally, a triangle meeting three copies would project to a base triangle $u<v<w$. Its two forms at each base vertex agree. Writing $a,b,c$ for their values at the three points, \eqref{eq:cross-edges} would give $a-b=b-c=a-c=1$, which is impossible.

Now take two distinct points in $W_v$. If their joining line has slope in $D_v$, choose a base edge $vw$ with that slope at $v$. The two points have the same neighbors in $W_w$. Otherwise, if their columns are adjacent in $J$, the two points are adjacent in $G_p$. In the remaining case their columns are equal or nonadjacent. Choose a common-neighbor column in $J$, taking any neighbor if the columns are equal. On this column the lines of slopes in $D_v$ through the two given points exclude at most $2|D_v|\le2(p+1)<q$ points. Any remaining point is a common neighbor in $W_v$.

It remains to consider points $(u,x)$ and $(v,y)$ in distinct copies. If $u,v$ are nonadjacent in the base graph, take their common neighbor $w$. The edges $wu,wv$ have distinct slopes at $w$, since pairing them would require $uv$ to be an edge. The neighbors of the two points in $W_w$ thus lie on two lines of distinct slopes, and their intersection is a common neighbor. If $u,v$ are adjacent, the neighbors of $(v,y)$ in $W_u$ form a nonvertical line $L$. If $x\in L$, the given points are adjacent. If $x\notin L$, Lemma~\ref{lem:slopes} gives a point $x'\in L$ in a column adjacent to that of $x$, with $xx'$ of slope outside $T$. Since $D_u\subseteq T$, the point $(u,x')$ is adjacent to both given points. This proves that all pairs are at distance at most two. Distinct points in the same column of a copy are nonadjacent, so $\operatorname{diam}(G_p)=2$.

\section{Proof of the Main Theorem}

Each vertex of $G_p$ has at most $q\Delta(J)$ neighbors in its own copy, since each neighboring column contributes at most $q$ points. Hence the order and maximum degree satisfy \begin{equation}\label{eq:parameters} N_p=(p^2+p+1)q^2,\qquad \Delta(G_p)\le(p+1)q+q\Delta(J). \end{equation} The prime number theorem gives $q\sim3p$, so $q\Delta(J)=O(q^{3/2})=o(pq)$. It follows that $\Delta(G_p)\le(1+o(1))\sqrt{N_p}$. As $p$ runs through the primes, the orders $N_p\sim9p^4$ increase and the ratio of consecutive orders tends to one.

Given a sufficiently large $n$, choose the largest $N=N_p\le n$ and put $a=n-N=o(N)$. In each copy mark \begin{equation*} h=\left\lceil\frac{a}{(p^2+p+1)q}\right\rceil=o(q) \end{equation*} vertical columns. Together the marked columns contain $(p^2+p+1)hq\ge a$ points. Choose any $a$ of these points and replace each by two nonadjacent copies. For every original edge, include all edges between the copies of its endpoints. A triangle would project to a triangle in $G_p$. Vertices lying over different original vertices remain at distance at most two, and the two copies of a duplicated vertex share a neighbor. The new graph is therefore triangle-free, has diameter two, and has exactly $n$ vertices.

A nonvertical line meets each marked column once. Thus each vertex gains at most $h$ neighbors in each adjacent plane, and its degree within its own plane at most doubles. The resulting maximum degree is at most \begin{equation*} (p+1)(q+h)+2q\Delta(J)=(1+o(1))\sqrt n. \end{equation*} Together with \eqref{eq:lower}, this proves Theorem~\ref{thm:main}. \hfill$\square$

\end{document}